\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,xcolor,fancyhdr}
\usepackage[margin=26mm,top=27mm,bottom=28mm,headheight=15pt]{geometry}
\definecolor{sea}{HTML}{006766}
\definecolor{ink}{HTML}{162E43}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,pdfauthor={Tuomas Peronvuo},pdftitle={Quantized cover times in finite Markov chains}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}

\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}

\newcommand{\1}{\mathbf 1}

\newcommand{\Var}{\operatorname{Var}}
\newcommand{\tr}{\operatorname{Tr}}

\newcommand{\poi}{\operatorname{Pois}}

\newcommand{\supp}{\operatorname{supp}}

\newcommand{\ip}[2]{\langle #1,#2\rangle}

\allowdisplaybreaks[1]
\begin{document}
\thispagestyle{empty}
\noindent{\color{sea}\sffamily\bfseries PROBABILITY AND MARKOV CHAINS \hfill 26 DECEMBER 2026}
\par\vspace{7mm}
\newcommand{\HH}{\mathsf H}
\newcommand{\UU}{\mathsf U}
\newcommand{\aaa}{\operatorname{av}}
\newcommand{\Law}{\mathcal L}
\newcommand{\Exp}{\mathrm{Exp}}
\newcommand{\hs}{\mathrm{HS}}
\newcommand{\ii}{\mathrm{i}}
\noindent{\LARGE\bfseries\color{ink} Quantized cover times in finite Markov chains\par}
\vspace{2.5mm}
\noindent{\large\color{sea} A directed cycle limit theorem at twice Kemeny's constant\par}
\vspace{2mm}
\noindent{\sffamily\normalsize\color{ink}\textbf{Tuomas Peronvuo}\quad{\color{sea}Independent Researcher}\par}
\vspace{2.5mm}
\noindent\textbf{Abstract.}
Consider any sequence of finite irreducible Markov chains, started in
stationarity, whose mean cover time is asymptotic to twice the mean time
to a stationary target. We show that the possible limiting laws of the
normalized Poissonized cover time are exactly the mean-one Erlang laws
of integer shape and the constant one. The second moment of the commute
time between stationary samples determines the shape. The mechanism
is geometric. Up to transport of stationary mass, the normalized matrix
of directed mean hitting times converges along subsequences to that of
a uniform directed cycle, or to the forward distance on a circle.
The limit law holds uniformly over initial states. We determine
the joint law of the discovery times weighted by stationary mass,
identify the limiting dynamics and spectrum, and prove a converse
using coverage of a random sample. No reversibility, degree bound, lower bound on stationary masses,
or increase in the number of states is assumed. Separately, for
every reversible chain on $n$ states we prove an additive lower bound
$K+n\log n-O(n\log\log n)$ on the stationary mean cover time and
a refinement involving returns across time scales.

\section{The limit laws}
Let $P$ be an irreducible transition matrix on a finite set $V$ of
size at least two, with stationary law $\pi$. Visits at time zero count.
Write $T_j$ for the hitting time of $j$, $C=\max_j T_j$, and
$K=\sum_j\pi_j\E_iT_j$ for Kemeny's constant, independent of $i$.
The superscript $\mathrm{ct}$ denotes the chain run at the epochs of an
independent rate-one Poisson process. It preserves all the means just
defined. Throughout the analytic argument we measure time in units of $K$,
and put
\[
 H_{ij}=\E_i T_j/K,\qquad R_{ij}=H_{ij}+H_{ji},\qquad
 g_j=\sum_i\pi_i H_{ij},\qquad \Gamma=\E_\pi C/K .
\]
Our hypothesis on a sequence of such chains is
\begin{equation}\label{hyp}
                          \Gamma\longrightarrow 2 .
\end{equation}
Section~\ref{finite} gives a self-contained proof that $\Gamma\ge2$.
The hypothesis is sharp even at a fixed order.

\begin{thm}[Quantization]\label{quant}
Under \eqref{hyp}, let $X,Y$ be independent with law $\pi$, and set
\[
             v=\Var(R_{XY}/2)=\tfrac14\E R_{XY}^2-1 .
\]
Every accumulation point of $v$ belongs to
$\{1,1/2,1/3,\ldots\}\cup\{0\}$. On any subsequence with $v\to1/r$,
where $r\in\{1,2,\ldots,\infty\}$ and $1/\infty=0$,
\begin{equation}\label{erl}
 \boxed{\quad C^{\mathrm{ct}}/(2K)\ \Longrightarrow\
    \begin{cases}
    (E_1+\cdots+E_r)/r,& r<\infty,\\
    1,&r=\infty,
    \end{cases}\quad}
\end{equation}
where the $E_i$ are independent unit exponentials. The conclusion
holds for any sequence of starting states and in all positive moments. It also holds for $C/(2K)$ in steps if $K\to\infty$.
Every listed law occurs with the number of states tending to infinity.
\end{thm}

In particular the variance of $C^{\rm ct}/(2K)$ differs from $v$ by
$o(1)$ along the entire sequence. For example, a limiting variance of
$2/3$ is impossible. No other fixed limiting law occurs even when the chains change at
every index.

\subsection{The limiting hitting times}
For $q\ge2$ let $\mathcal X_q=\Z/q\Z$ with uniform measure $\nu_q$.
Let $\mathcal X_\infty=\R/\Z$ with Lebesgue probability $\nu_\infty$.
With representatives in $[0,q)$ or $[0,1)$ as appropriate, define
\begin{equation}\label{kernel}
 \HH_q(x,y)=\frac{2((y-x)\bmod q)}{q-1},\qquad
 \HH_\infty(x,y)=2((y-x)\bmod 1).
\end{equation}
In units of $K$ the associated process jumps one step forward at rate
$(q-1)/2$ on the finite cycle. On the circle it moves forward with
constant speed $1/2$. In either case its mean time to a uniform point
is one.

For a coupling $\rho$ of $\pi$ and $\nu_q$ draw two independent pairs
$(I,x),(J,y)$ from $\rho$. Define
\[
 d_q(H)=\inf_\rho\left(\E_{\rho\otimes\rho}
                |H_{IJ}-\HH_q(x,y)|^2\right)^{1/2}.
\]
Thus a state may be coupled to a small interval of positions. The
metric information concerns stationary samples, with no assertion of
uniform approximation over rare states.

\begin{thm}[Cycle geometry]\label{geometry}
Under \eqref{hyp}, from every subsequence one can extract a further
subsequence and a single $q\in\{2,3,\ldots,\infty\}$ for which
$d_q(H)\to0$. On that subsequence $v\to 1/(q-1)$, interpreted as
zero on the circle. Conversely under \eqref{hyp}, convergence of $v$
to this value forces $d_q(H)\to0$.
\end{thm}

For a reversible chain $H_{ij}-H_{ji}=g_j-g_i$. In every limiting
model $g$ is constant. Thus only the two-state model can arise under
reversibility. A one-way cycle of three phases gives the
density $4t e^{-2t}$ for the limiting variable in \eqref{erl}.

\subsection{A converse and limiting dynamics}
Let $J_1,\ldots,J_k$ be independent samples of $\pi$, also independent
of the walk, and put $C[k]=\max_{j\le k}T^{\rm ct}_{J_j}$. Say that
the sampled cover approximates the full cover if for each $\epsilon>0$
\begin{equation}\label{visible}
 \lim_{k\to\infty}\limsup_{n\to\infty}
       \PP_{\pi_n}(C^{\rm ct}-C[k]>\epsilon K)=0 .
\end{equation}
Here $n$ denotes the sequence index. We suppress it wherever possible.
\begin{thm}[Converse]\label{converse}
Condition \eqref{hyp} is equivalent to \eqref{visible} together with
the following compactness property. From every subsequence one can
extract a further subsequence on which $d_q(H)\to0$ for some fixed
$q\in\{2,3,\ldots,\infty\}$.
\end{thm}

\begin{thm}[Process and inverse generator]\label{process}
Along a subsequence in Theorem~\ref{geometry} there are maps
$\varphi_n:V_n\to\mathcal X_q$ such that at stationarity
$\varphi_n(X^{\rm ct}_{sK})$ converges in finite-dimensional distributions
to the stationary process described after \eqref{kernel}.
The inverse of $K(I-P)$ on the mean-zero subspace, extended by zero on
constants, converges after transport in Hilbert--Schmidt norm to the
operator with kernel $1-\HH_q$. Its nonzero limiting eigenvalues are
\begin{equation}\label{spec}
 \begin{cases}
 \displaystyle\frac{2}{(q-1)(1-e^{2\pi\ii j/q})},
           &q<\infty,\quad j=1,\ldots,q-1,\\[4pt]
 \displaystyle\frac{\ii}{\pi j},&q=\infty,\quad j\in\Z\setminus\{0\}.
 \end{cases}
\end{equation}
Here spectral convergence is away from zero, counting algebraic
multiplicities. In exponential and Fourier expressions $\pi$ denotes
the circular constant.
\end{thm}

\subsection{Scope and context}
Kemeny's constant is a random-target hitting time \cite{KS}. Extremal
questions for the constant itself on digraphs include \cite{Kirkland}.
Our question concerns the ratio of two expectations for the same
chain. For reversible chains, Aldous and Fill \cite{AF} ask for the
lower bound $(|V|-1)\sum_{j=1}^{|V|-1}1/j$ on $\E_\pi C$.
The two comparisons use different benchmarks. This paper does not
settle their unrestricted order-only problem. Work on that problem
by Goel, Long and Aquila \cite{Goel,Long,Aquila} develops the network
and ordering methods used in the starting inequality.

Theorem~\ref{uniform} below proves the uniform starting-state
assertion. Theorem~\ref{strong} upgrades stationary geometry to all
pairs for a fixed finite $q\ge3$ and gives a counterexample at $q=2$.
Theorems~\ref{paths} and \ref{discover} describe paths and discovery of
mass. Corollary~\ref{entropy} shows that bounded entropy production
over time $K$ forces the exponential law.

Section~\ref{additive} can be read directly after Section~\ref{finite}.
It proves a bound for all reversible chains, without hypothesis
\eqref{hyp}. It separates two possible notions of near minimality.
When $n\to\infty$, a stationary mean cover asymptotic to $n\log n$
requires $K=o(n\log n)$, whereas one asymptotic to $2K$ in the
reversible setting requires $K/(n\log n)\to\infty$.

The companion paper \cite{PeronvuoKemeny} supplied the finite directed
comparison, its equality cases and a reversible stability result. We
include the basic comparison here. Our main task is to determine all
limiting geometries when time reversal changes the dynamics. The proof
uses successive covers started at the previous last state. Their orders
severely constrain one another. We apply those constraints to an infinite
stationary sample, retaining ties and vertices of arbitrarily small mass.

\section{A finite comparison with an error term}\label{finite}
In normalized time the generator is $K(P-I)$. First allow an auxiliary
clock. Put $L=K\operatorname{diag}(\pi)(I-P)$. Its row and column sums
vanish. Use generator $-L$ and charge $w_i$ per unit time at $i$, where
$w$ is a probability column. Write $H^w_{ij}$ for the mean charge
until hitting $j$. For $w=\pi$ this gives $H$ by the first-step
equations. Let $G$ have $(i,j)$ entry equal to mean time at $j$ before
cover from $i$ in the auxiliary clock, before applying charges.
Then $\pi^TG\pi=\Gamma$. The backward network with generator $-L^T$
gives the transpose matrix $G^T$ and corresponds after charging $\pi$
to the stationary time reversal.

Indeed, for nonempty $J$ the mean occupation matrix up to first hitting
$J$ is the inverse of the principal submatrix of $L$ outside $J$, padded
with zero rows and columns. For $J=V$ it is zero. This follows by the
killed first-step system. The cover matrix is the alternating sum of
these matrices with signs $(-1)^{|J|+1}$, by inclusion-exclusion for
the maximum of hitting times. These formulas commute with transposition.
They also show that $g_j^w=\sum_i w_iH^w_{ij}$ is the same in both
directions.

Let $B$ be the inverse of $L$ on $\1^\perp$ extended by zero on constants.
Applying $L$ to the mean charge vector for target $j$ gives $w-e_j$.
Consequently
\begin{equation}\label{solver}
 H^w_{ij}=(e_i-e_j)^TB(w-e_j),\qquad
 H^w_{ij}+H^w_{ji}=R_{ij}.
\end{equation}
The second expression is independent of $w$ and the direction.
To avoid circularity one may initially define $K$ using a fixed
start and then apply the next observation.
Averaging the first one in $j$ against $w$ gives a constant $K(w)$ in
$i$, equal to $w^TRw/2$. In particular $K(\pi)=1$, justifying the
normalization. In the rest of the paper a star superscript denotes
time reversal, with
\begin{equation}\label{reverse}
             H^*_{ij}=H_{ji}+g_j-g_i .
\end{equation}
This follows by centering $B$ on both sides at $\pi$, or directly
from \eqref{solver}. Hitting means obey the triangle inequality. The
following exact identity will also be essential for $x\ne y$,
\begin{equation}\label{race}
   R_{xy}\,\PP_i(T_y<T_x)=H_{ix}+H_{xy}-H_{iy}.
\end{equation}
Stop at the first hit of $x$ or $y$ and use the strong Markov property.
If $x=y$ both sides are zero, with either tie convention.

\subsection{A weighted discovery formula}
For an arbitrary target set $D$ with positive probability weights
$(b_x:x\in D)$ and any given walk and clock, list its first visits in
reverse order as $i_1,\ldots,i_d$. Put $s_j=\sum_{\ell\le j}b_{i_\ell}$,
$L_*=i_1$. Denote forward discovery order by $\prec$. In this paragraph
$h_{xy}$ are mean hitting costs for the clock being used. If $C_D$ is
the corresponding cost to cover $D$, then
\begin{align}
 \E_i C_D
 &= \sum_x b_x h_{ix} + \E_i\sum_x b_x h_{xL_*}+\E_i S,\label{order}\\
 S&=\sum_{j=2}^{d}\frac{b_{i_j}}{s_j s_{j-1}}\sum_{\ell<j} b_{i_\ell}
   \big(h_{i_j i_\ell}+h_{i_\ell L_*}-h_{i_j L_*}\big)\ge0. \notag
\end{align}
The weights may differ from the charging law. For numbers $t_j$ the
identity
\[
 t_1-\sum_j b_{i_j}t_j
   =\sum_{j=2}^d\frac{b_{i_j}}{s_js_{j-1}}\sum_{\ell<j}
           b_{i_\ell}(t_\ell-t_j)
\]
telescopes successive prefix averages. Apply it to the costs when
$i_j$ is first visited. At that time the remaining set is known. Thus
one can take conditional expectation of the whole inner sum, replacing
$t_\ell-t_j$ there by the mean cost from $i_j$ to the corresponding
remaining site. Only after this step use the displayed identity for
$t_j=-h_{i_j L_*}$. This proves \eqref{order} without conditioning the
walk on the future last site. In particular
\begin{equation}\label{pairslack}
 S\ge\sum_{x\prec y} b_x b_y\big(h_{xy}+h_{yL_*}-h_{xL_*}\big).
\end{equation}

\subsection{Copositivity and a typical set}
Set $F=(G+G^T)/2-R$. We claim $w^TFw\ge0$ for every $w\ge0$.
Minimize the quadratic form on the probability simplex. At a minimizer
$w$ the entries of $Fw$ on $D=\supp w$ are equal to $w^TFw$ by
first variation within that face. Choose $i\in D$ minimizing $g^w_i$
on $D$. Apply \eqref{order} with target law $w$ and charge $w$ in
each direction. Covering all states costs at least as much as covering
$D$, so both $(Gw)_i$ and $(G^Tw)_i$ are at least
$K(w)+g_i^w=(Rw)_i$. This proves the claim by homogeneity. In
particular $\Gamma\ge2$.

Write $\delta=\Gamma-2$, $u=F\pi$. For $z_i=\pi_i\1_{\{u_i<0\}}$,
$0\le z^TFz\le\pi^TG\pi=\Gamma$. The quadratic at $\pi+\alpha z$
is nonnegative for every $\alpha\ge0$. Since $\pi^Tu=\delta$,
minimizing in $\alpha$ gives
\begin{equation}\label{u}
 \sum_i\pi_i|u_i|\le \delta+2\sqrt{\Gamma\delta},\qquad
 1+g_i+u_i=\tfrac12\big((G\pi)_i+(G^T\pi)_i\big).
\end{equation}
We also have $0\le g_j\le\Gamma$ and $H_{ij}\le 1+g_j$ by the
triangle inequality averaged over an intermediate stationary target.
These bounds hold in both directions. In particular $R\le6+o(1)$
under \eqref{hyp}.

\section{Orders seen by stationary samples}\label{sample}
Pass to a subsequence on which $v$ and the law of $g_X$ converge,
$X\sim\pi$. Let $m$ be the minimum of the support of the limiting law.
Choose $\epsilon_n\downarrow0$ sufficiently slowly that
\[
  D=\{i: |u_i|\le\epsilon_n,\ g_i\ge m-\epsilon_n\},
  \qquad b=\pi(\cdot\mid D)
\]
has $\pi(D)\to1$ and contains an $i_0$ with $g_{i_0}\to m$. This is
possible by \eqref{u} and by first working with each fixed positive
tolerance. All subsequent tours run until they cover $D$, including
their starting state if it lies in $D$. Costs use the original clock
in units of $K$. Write $L_*$ for a tour's last site, and $S$ for
\eqref{order} in that direction with weights $b$.

For either direction, uniformly in $i$ and $j$, the two weighted means
$\sum_x b_x H_{ix}$ and $\sum_x b_xH_{xj}$ equal $1+o(1)$ and
$g_j+o(1)$, respectively, since the kernels are bounded. Apply
\eqref{order} to both directions and add. Each full cover dominates
its corresponding tour. For $i\in D$, each direction separately satisfies
\begin{equation}\label{good}
  0\le \E_i\big[S+g_{L_*}-m+\epsilon_n\big]
       \le 2(g_i-m)+o(1).
\end{equation}
Indeed, the sum of the two left-hand expectations is at most
$2(1+g_i+u_i)-2(1+m-\epsilon_n)+o(1)$.
The errors here are uniform. The two summands inside the expectation
are nonnegative when the second is grouped as $g_{L_*}-m+\epsilon_n$.

\subsection{An array of tours}
Start a forward tour at $i_0$. Start the next one at the preceding
last site, using fresh randomness, and continue. Also run a fresh
reverse tour from the end of each forward tour. For every fixed round,
\eqref{good} implies by induction
\begin{equation}\label{goodround}
                 \E S\to0,\qquad \E|g_{L_*}-m|\to0
\end{equation}
for both tours. Independently of these tours draw an infinite list of
independent $b$-samples $X_1,X_2,\ldots$. For each label $y$ run
an auxiliary forward tour from $X_y$, conditionally independent given
the samples. We will use this last tour only on the limiting event
$g_y=m$.

Each tour orders $D$ by discovery. Divide $[0,1)$ into consecutive
intervals of lengths $b_i$ in that order. Give every label an independent
uniform position in its state's interval, using new randomization for
each tour. Write $U_x$ for the position of label $x$ in the tour under
consideration. Conditional on the tour these positions are independent
uniforms, excluding the starting label for an auxiliary tour. Two labels
for one state can be ordered either way. Their commute distance is zero.

Retain the sample arrays $H_{xy}=H_{X_x X_y}$, $g_x=g_{X_x}$, the
ranks in each tour and, for each main or reverse tour, the marks
\[
               h_x=H_{X_x L_*},\qquad d_x=R_{X_x L_*},
\]
using the kernel of that tour's direction for $h$. Keep the analogous
marks for the auxiliary tours. By compactness of the laws on a countable
product of bounded closed intervals, pass to a joint weak limit. From
now through Section~\ref{classification} these letters denote the
limiting arrays. Comparisons of ranks of distinct labels have no ties
almost surely whenever the starting label is excluded as above. Thus
bounded expressions continuous off these ties pass to the limit in
expectation. In every main or reverse tour the ranks are dense and
empirically uniform almost surely.

Write $\aaa_y f_y=\lim_{k\to\infty}k^{-1}\sum_{y\le k} f_y$.
A restriction below this symbol always inserts an indicator, retaining
the full denominator $k$. Almost surely, for each fixed $x$ in each
main or reverse tour,
\begin{align}
  \aaa_y H_{xy}=1,\quad \aaa_y H_{yx}=g_x,\quad \aaa_y g_y=1,
  \qquad g_x\ge m,\label{averages}\\
  \aaa_y h_y=m,\quad \aaa_y d_y=1+m,\quad
  \lim_{k\to\infty}\frac1{k^2}\sum_{x,y\le k}R_{xy}^2
                      =4(1+\lim_n v_n).\label{second}
\end{align}
For clarity, at finite $n$, conditioning on the tours and on the fixed
sample if present, the mean-square errors of the averages are
$O(1/k)+o_n(1)$ by boundedness, \eqref{goodround} and $\pi(D)\to1$.
For the double average only index pairs with overlap contribute to
the variance, and its diagonal affects the mean by $O(1/k)$.
Pass first to the limit at fixed $k$, then use summability along
$k=\ell^2$ and boundedness to interpolate. This argument also applies
with the reversed kernel. Throughout, countably many almost sure
statements are imposed simultaneously.

\subsection{Saturated triangle inequalities}
Write $x<y$ when $U_x<U_y$ in the current tour. Sampling two labels
in \eqref{pairslack} and using \eqref{goodround} gives almost surely
\begin{equation}\label{sat}
  H_{xy}=h_x-h_y \quad(x<y),\qquad
  H_{xz}=H_{xy}+H_{yz}\quad(x<y<z).
\end{equation}
The reversed tour uses $H^*$. For the auxiliary tour from $X_y$,
\eqref{sat} holds among the other labels on $\{g_y=m\}$. To see this,
multiply the pair slack by a continuous cutoff in $g_y$ that is
one at $m$, between zero and one, and zero beyond distance $\eta$
from $m$. Conditional on $X_y$ the other samples are independent of
this tour. By \eqref{good} the weighted expectation is at most
$2\eta+o(1)$. Send $n\to\infty$ and then $\eta\downarrow0$.

The original triangle inequalities and \eqref{sat} imply
\begin{align}
  \max(R_{xy},R_{yz})\le R_{xz}\le R_{xy}+R_{yz}
       &\quad(x<y<z),\label{mono}\\
   R_{xy}\le d_x,\qquad d_x\ge d_y
       &\quad(x<y).\label{monod}
\end{align}
For instance $H_{yx}\le H_{yz}+H_{zx}$ gives $R_{xy}\le R_{xz}$.
The same reasoning applies to a triple ending at $L_*$, by the
first identity of \eqref{sat}. These assertions include ties in state.
By \eqref{averages}--\eqref{sat}, with $t=1+m$,
\begin{equation}\label{profile}
  h_x=t-\aaa_{y<x} R_{xy},\qquad
  g_x=m-h_x+\aaa_{y>x} R_{xy}.
\end{equation}
In particular $0\le h_x\le 6(1-U_x)$ and
$0\le g_x-m\le6(1-U_x)$.

\subsection{How a new tour can change the order}\label{transitions}
Use unstarred notation for a main forward tour. Conditional on its
history and the samples, consider the new comparison of a pair $x<y$.
The reverse tour from its last site puts $y$ before $x$ almost surely
if $R_{xy}>0$. In fact, the finite conditional probability of putting
$x$ first, multiplied by $R_{xy}$, is by \eqref{race} and \eqref{reverse}
\[
       H^*_{L_* y}+H^*_{yx}-H^*_{L_* x}
                    =h_y+H_{xy}-h_x ,
\]
which vanishes in the limit. Hence \eqref{profile} for the reverse
tour bounds $g_x-m$ by the forward sum over $y<x$ of $R_{xy}$
with the same averaging convention. We have the two-sided estimate
\begin{equation}\label{edges}
              0\le g_x-m\le6\min(U_x,1-U_x).
\end{equation}

Write $<'$ for the next main forward order and $<^{(y)}$ for the
auxiliary order from sample $y$. For $x<y$ and $x<y<z$, respectively,
the following identities hold for conditional probabilities given
the data so far, denoted by $\mathcal F$.
\begin{align}
 R_{xy}\PP(y<'x\mid\mathcal F)&=d_x-d_y,\label{flip}\\
 R_{xz}\PP(z<^{(y)}x\mid\mathcal F)&=R_{xy}.\label{restart}
\end{align}
For \eqref{flip} the finite expression is
$H_{L_* x}+H_{xy}-H_{L_* y}$, with $H_{L_* x}=d_x-h_x$.
For \eqref{restart} it is $H_{yx}+H_{xz}-H_{yz}$.
Both simplify by \eqref{sat}. Here $\mathcal F$ contains the sampled
kernel and marks and ranks of main tours up to and including the
current one, excluding the new and auxiliary tours. To pass conditional
equalities to the limit, first multiply each finite identity by a
bounded continuous function of finitely many of the indicated old
coordinates and the indicated old rank comparisons. Rank ties have
limiting probability zero. The resulting limit identities extend to
all bounded old-data tests by the monotone class theorem. Keeping the
factor $R$ throughout handles repeated samples. In particular all these
rules can be used after choosing labels measurably from the old arrays.

\section{Classification of the limiting orders}\label{classification}
We work almost surely in one main tour. The proof applies to every
main tour simultaneously. Let
\[
           A=\sup_x d_x,\qquad B_0=\inf_x d_x .
\]
The marks are nonincreasing with rank. On the dense set of ranks they
therefore have a monotone extension to $[0,1]$ (values at sampled
points are retained). The empirical law $\mu$ of the marks exists
and is the law of this function of a uniform variable, since bounded
monotone functions and their continuous transforms are Riemann
integrable. Its mean is $t$ and its support has endpoints $B_0,A$.
For any value $c$, the labels with $d_x=c$ occupy an interval up to
its endpoints, so their frequency is $p_c=\mu\{c\}$, simultaneously
for all $c$.

We use a simple observation about exceptional labels. The arrays for
the main tours are invariant in law under finite permutations of sample
labels. If a bounded nonnegative quantity attached equivariantly to
each label has zero empirical average almost surely, then it vanishes
for every label almost surely, by taking expectations. The same holds
for a double average and all distinct pairs. The observation can be
restricted to any invariant event. In particular no label lies outside
the support of $\mu$. Indeed, apply it to each rational open interval
of zero empirical mass, including the indicator of that zero-mass event.

\begin{lem}[Distance to the end]\label{end}
For every label $x$, $\lim_{U_z\uparrow1}R_{xz}=d_x$.
\end{lem}
\begin{proof}
The limit exists and is at most $d_x$ by \eqref{mono}--\eqref{monod}.
Let $a_x$ be the nonnegative shortfall. For $x<z$ it is at most
$d_x-R_{xz}$. For fixed $z$ the upper empirical average over all $x$
of $a_x$ is bounded by
\[
     t-(1+g_z)+12(1-U_z)\le12(1-U_z).
\]
Here we used $\aaa_x R_{xz}=1+g_z$, dropping a tail in the $R$ sum
and bounding $a_x$ on that tail. Take $U_z\uparrow1$ and apply the
exceptional-label observation.
\end{proof}

\subsection{The six possible orders of three labels}
Fix $x<y<z$, and write $a=R_{xy}$, $b'=R_{yz}$, $c=R_{xz}$.
For an order $ijk$ the triangle slack is $H_{ij}+H_{jk}-H_{ik}$.
Using \eqref{sat} for the current order gives the entire table.
\begin{center}
\begin{tabular}{@{}cccccc@{}}
\toprule
$xyz$ & $xzy$ & $yxz$ & $yzx$ & $zxy$ & $zyx$\\
\midrule
$0$ & $b'$ & $a$ & $c-a$ & $c-b'$ & $a+b'-c$\\
\bottomrule
\end{tabular}
\end{center}
Only zero entries are allowed in another forward order satisfying
\eqref{sat}. This table will also be used for auxiliary tours on
their event of saturation.

\begin{lem}[Distinct levels]\label{levels}
For $d_x>d_y$ the distance is determined by the two levels and $B_0$.
\[
 \begin{array}{lll}
  B_0=0: & R_{xy}=d_x-d_y,\\
  B_0>0: & d_y=B_0,\quad R_{xy}=d_x .
 \end{array}
\]
\end{lem}
\begin{proof}
We have $x<y$ and $0<d_x-d_y\le a\le d_x$. For $d_y=0$ this
suffices. Otherwise take $z$ tending to the right endpoint. Then
$c\to d_x$ and $b'\to d_y$ by Lemma~\ref{end}, so eventually $c>b'>0$.
An inversion of $x,y$ in the next tour has positive conditional
probability by \eqref{flip}.

If $d_x-d_y<a$, then $c<a+b'$ for all sufficiently late $z$.
Only $yzx$ permits the inversion, so $c=a$ for each such $z$,
and $a=d_x$. The only orders available are $xyz$ and $yzx$.
Neither inverts $y,z$, so \eqref{flip} forces $d_y=d_z$. Hence
$d_y=B_0>0$.

If $d_x-d_y=a$, eventually $c>\max(a,b')$. The inversion now occurs
with probability one, forcing $zyx$. Thus $d_y-d_z=b'$ by
\eqref{flip}, and passage to the end gives $B_0=0$.
\end{proof}

\subsection{Positive infimum}
Suppose $B_0>0$. If all $d_x=A$, then all $R_{xy}\le A=t$.
Since $\aaa_y R_{xy}=1+g_x\ge t$, equality holds in the average for
every $x$. To see that it holds for every distinct pair, apply
bounded convergence to the average for fixed $x$, using exchangeability
of the other labels. Thus $R_{xy}=A$ for all distinct labels,
$g_x=m=1$, and $A=2$. By \eqref{profile}, $h_x=2-2U_x$, giving
\begin{equation}\label{circle}
                         H_{xy}=\HH_\infty(U_x,U_y).
\end{equation}

If the marks are nonconstant, Lemma~\ref{levels} leaves just two
levels $A>B_0$ of positive frequencies. Their cross distances equal
$A$. For any $x$ in the lower block, $R_{xy}\le d_y$ for all $y$,
so $\aaa_y R_{xy}\le t$. Again equality holds, $g_x=m$, and the
within-block distances between distinct labels are all $B_0$ by the
same exchangeability argument. Pick a label $w$ in the first block
and $x<y<z$ in the second. In the auxiliary tour from $y$, $z$
precedes $x$ with probability one by \eqref{restart}. But the triple
$w,x,z$ has distances $(A,B_0,A)$. The table allows only $wxz$
and $xzw$. This contradiction eliminates the nonconstant case.

\subsection{Zero infimum}
Suppose $B_0=0$. Distinct mark levels have distance equal to their
absolute difference. In particular $1+g_x\ge d_x-t$ by averaging
$R_{xy}\ge d_x-d_y$. Let $U_x\downarrow0$ in \eqref{edges} to get
\begin{equation}\label{A}
                              A\le2t .
\end{equation}
Consider a label at any interior level $c\in(0,A)$. Distances within
this level are at most $c$ by \eqref{monod} and at most $A-c$ by
\eqref{mono} using an earlier label at a higher level. For $Z\sim\mu$,
with expectations here taken for the fixed realized measure, this gives
\begin{equation}\label{interior}
  t\le1+g_x\le \E|Z-c|+p_c\min(c,A-c).
\end{equation}
The chord of $z\mapsto |z-c|$ between zero and $A$ gives the identity
\begin{align}
 t-\E|Z-c|
 &= c(2t/A-1)+
    \E\frac{2\min(c,Z)(A-\max(c,Z))}{A}\notag\\
 &\ge c(2t/A-1)+2p_c c(1-c/A)
 \ge p_c\min(c,A-c).\label{chord}
\end{align}
All inequalities must be equalities. In particular $A=2t$ and
$\mu$ is supported on $\{0,c,A\}$, since the nonnegative integrand
is strictly positive throughout $(0,A)$. The sampled interior value
is in the support, hence $p_c>0$ and $c=A/2$. Both endpoints have
positive mass. For all labels at this middle level $g_x=m$ and all
their pairwise distances off the diagonal equal $c$, by saturation
of \eqref{interior} and exchangeability.

Choose $w<x<y<z<v'$ at levels $A,c,c,c,0$. In the auxiliary tour
from $y$ the endpoint labels $w,v'$ must enclose both $x$ and $z$,
since the table for each triple with the two endpoints has distances
$(c,c,2c)$. The triple $w,x,z$ has all three distances $c$ and
allows only cyclic permutations. As $w$ is first or last among this
triple, $x$ must precede $z$. This contradicts \eqref{restart} as
before. There are no interior labels.

\subsection{A rotation forces equal masses}\label{rotation}
Only $A$ and zero remain, with positive frequencies. The final block
of zeros has mass $p=1-t/A\in(0,1)$. It is a single equivalence class
for the relation $R_{xy}=0$, and its distance to all other labels is
$A$. The triangle inequality makes this an equivalence relation, and
\eqref{mono} makes its classes intervals in the order. The diameter
of the sample is $A$. In the next order the positive-infimum case
cannot occur, since there are distinct labels at zero distance.
Consequently the next final block has the same mass $p$ because the
diameter and $t$ have not changed. This holds at every round.

By \eqref{flip}, every pair crossing the final block is inverted with
probability one. Every positive-distance pair in its complement
retains its order. Thus on the ordered set of classes each step moves
exactly the last class to the front. This conclusion applies
simultaneously to all pairs, including in the presence of classes
of zero frequency. While a positive fraction of the original order
remains unselected, the next last class must be drawn entirely from
that remainder and have frequency $p$. After $\lfloor 1/p\rfloor$
steps a remainder of frequency strictly between zero and $p$ is
therefore impossible. Hence $p=1/q$ for an integer $q\ge2$.
The $q$ selected classes occupy consecutive rank intervals of length
$1/q$ in the original order. There are no sampled labels left between
them, since no rank equals a rational boundary almost surely.

Every pair of different classes has distance $A$, since one of the
classes becomes terminal. Thus $1+g_x=(1-1/q)A=t$ for every $x$.
Averaging gives $m=1$ and $A=2q/(q-1)$. The formula for $h_x$ in
\eqref{profile} now yields
\begin{equation}\label{finitecycle}
                  H_{xy}=\HH_q(\lfloor qU_x\rfloor,\lfloor qU_y\rfloor).
\end{equation}
This completes the order classification.

\subsection{From the sample to the kernel}
In \eqref{circle} the empirical double average of $R^2$ is $4$.
In \eqref{finitecycle} it is $4q/(q-1)$. By \eqref{second} the choice
of $q$ is therefore deterministic along the extracted subsequence,
including $q=\infty$. At finite $n$, conditional on the first tour,
sample a state with law $b$ and its uniform interval position. This
couples $b$ to a uniform phase, using the rank itself on the circle
or its bin $\lfloor qU\rfloor$ otherwise. The expected squared error
of two independent draws conditional on this tour, averaged over
the tour, tends to zero by the two-label limit just proved. The
discontinuities of the model kernels have zero probability for the
limiting independent uniform ranks. Some deterministic tour achieves
at most this error. Mix its coupling with the product of the law on
$D^c$ and uniform phase, using weight $\pi(D^c)$ for the latter.
Boundedness makes the additional error $o(1)$. This proves the
compactness assertion of Theorem~\ref{geometry}. The formula for $v$
also follows directly by taking second moments under a coupling.
Uniqueness of the possible $q$ at a given limiting $v$ gives the last
assertion by the subsequence principle.

\section{From geometry to cover times}\label{times}
We first prove the stationary law and the converse, then remove the
starting-law restriction from the conclusions.

\subsection{Hitting a target and covering a sample}
All times in the proofs below are Poissonized and divided by $K$
unless otherwise stated. For a fixed target $j$ the killed occupation
kernel relative to $\pi$ is
\begin{equation}\label{kill}
                    Z_j(i,y)=H_{ij}+H_{jy}-H_{iy}.
\end{equation}
Indeed this vanishes for $i=j$ and for $y=j$. Applying $K(I-P)$ in
$i$ gives $\1_{\{i=y\}}/\pi_y$ away from $j$, using
$K(I-P)H_{\cdot j}=\1-e_j/\pi_j$. The boundary system is invertible.
For independent $\pi$-samples $Y_1,\ldots,Y_\ell$ with $Y_0=i$,
\begin{equation}\label{mom}
 \E_i (T_j^{\rm ct}/K)^\ell
  =\ell!\,\E\prod_{a=1}^\ell Z_j(Y_{a-1},Y_a).
\end{equation}
Integrate over the ordered simplex of $\ell$ times before killing
and apply the Markov property. In particular uniformly bounded $H$
gives a common exponential moment near zero for these hitting times.

Suppose along a subsequence that $H$ is bounded and $d_q(H)\to0$.
Choose couplings with vanishing squared error. Draw $k+1$ independent
coupled pairs, the first for the starting state $I$, the next $k$ for
targets. Select a target $J$ furthest forward from the starting phase
in the model, breaking ties by sample index. For every other sampled
target $z$ the strong Markov property and \eqref{race} give
\begin{equation}\label{late}
 \E_I (T_z^{\rm ct}-T_J^{\rm ct})^+/K
       =H_{Jz}\PP_I(T_J<T_z)\le H_{Iz}+H_{zJ}-H_{IJ}.
\end{equation}
The right side is zero in the model. Its expectation is $o(1)$ for
fixed $k$, since selection uses only a finite list. Thus the sampled
cover and the chosen hitting time differ by $o(1)$ in normalized
$L^1$.

Use \eqref{mom} with additional independent coupled pairs for the
$Y_a$. For each fixed $\ell$, every factor can be replaced in mean
by its model version with total error $o(1)$, by boundedness and
the pairwise coupling bound. This applies also to the selected pair
by summing errors over its $k$ possible indices. On a finite cycle
the corresponding hitting time is a sum of $D_k$ independent
exponentials of rate $(q-1)/2$, where $D_k$ is the greatest number
of forward steps to any of the $k$ sampled phases. An empty sum is
zero. On the circle the kernel \eqref{kill} equals twice the
indicator that $y$ lies on the forward arc from $i$ to $j$, up to
null endpoints. In \eqref{mom} this requires the $\ell$ samples to
be in order on that arc. If the longest sampled forward distance
is $D_k\in[0,1)$, the resulting moment is $(2D_k)^\ell$ conditional
on the phases. Moment determinacy follows from the exponential bound.
Thus $C[k]/K$ converges in law and mean to the described random time.

As $k\to\infty$ these model times converge in law and mean to a sum
of $q-1$ exponentials of rate $(q-1)/2$ on the finite cycle, and
to $2$ on the circle. Write $W_q$ for this limit, in units of $K$.
Under \eqref{hyp} we consequently have
\begin{equation}\label{dif}
     \lim_{k\to\infty}\limsup_n
           \E_\pi(C^{\rm ct}-C[k])/K=0
\end{equation}
on the chosen subsequence, by subtraction of means. This proves
convergence in law of $C^{\rm ct}/K$ there. It gives \eqref{dif} on
the entire sequence as well. Otherwise choose a subsequence with a
positive lower bound for $k$ increasing to infinity. Monotonicity
then gives that bound for every fixed $k$ along a further subsequence
with a limiting model, a contradiction.

\subsection{Uniform tails and the converse}\label{tails}
Whenever the stationary laws of $C^{\rm ct}/K$ are tight, so are the
laws from all starts. Hit an independent stationary target first, at
mean cost one, then cover anew. The second cost has the stationary
law unconditionally. For $p(s)=\max_i\PP_i(C^{\rm ct}>sK)$, the Markov
property gives $p(s+t)\le p(s)p(t)$. A common $s$ with $p(s)\le1/2$
therefore gives uniform exponential tails. Under \eqref{hyp} the
stationary means already imply tightness. This proves convergence in
all positive moments.

For sufficiency in Theorem~\ref{converse}, \eqref{visible} gives
tightness at stationarity since $\E_\pi C[k]/K\le k$. The preceding
argument gives a bounded $\Gamma$ and hence a bounded $H$. On any
further subsequence with a limiting kernel, the sampled-cover result
and \eqref{visible} imply convergence to $W_q$ by testing bounded
Lipschitz functions. Uniform tails give convergence of means to two.
Every subsequence permits this extraction, proving the converse.
The reverse implication follows from Theorem~\ref{geometry} and
\eqref{dif}.

\subsection{No exceptional starting states}\label{allstarts}
\begin{thm}[Uniformity in the start]\label{uniform}
Under \eqref{hyp} one has $\sup_i|\E_i C/K-2|\to0$.
On each subsequence of Theorem~\ref{geometry} the conclusion
\eqref{erl}, including all positive moments, holds for every sequence
of initial states or initial laws.
\end{thm}
\begin{proof}
Fix a subsequence with model $q$. The column means $g$ converge to
one in $L^2(\pi)$ by the coupling and Jensen's inequality. Use
\eqref{order} on the set $\{g\ge1-o(1)\}$ with threshold chosen
slowly enough that its mass tends to one, and weights equal to
conditioned stationary mass. The first term is uniformly $1+o(1)$,
and the second at least $1-o(1)$ as in \eqref{good}. Hence
$\gamma_i=\E_i C/K\ge2-o(1)$ uniformly, so
$\sum\pi_i|\gamma_i-2|\to0$.

Choose $l=q$ representatives for finite $q$, or any fixed $l\ge3$
on the circle. Label them $w_0,\ldots,w_{l-1}$, with desired phases
$\theta_j=j$ on the finite cycle and $\theta_j=j/l$ on the circle.
They may be chosen so that
\begin{align}
  &\gamma_{w_j}=2+o(1),\qquad
   H_{w_i w_j}=\HH_q(\theta_i,\theta_j)+o(1),\label{rep1}\\
  &\int \left(|H_{w_j y}-\HH_q(\theta_j,u)|
            +|H_{y w_j}-\HH_q(u,\theta_j)|\right)d\rho(y,u)=o(1).
       \label{rep2}
\end{align}
For finite $q$ sample the representatives independently conditional on
their phases. On the circle condition on small disjoint neighborhoods
of the desired points. With fixed neighborhood sizes all integrated
coupling errors tend to zero in mean by division by the fixed
conditioning probabilities. Shrink the neighborhoods slowly. Translates
of the circle kernel are continuous in $L^1$, and the target
off-diagonal values are continuous at the distinct phase pairs.
This gives simultaneous deterministic choices. In particular the
representatives are distinct eventually.

Let $\sigma$ be the first hit of the representative set in normalized
time. For arbitrary $z$,
\[
  \frac1l\sum_j H_{z w_j}=\E_z\sigma+
      \E_z\left[\frac1l\sum_j H_{X_\sigma w_j}\right],
\]
where $X$ here runs in normalized time. The term in brackets tends
uniformly to one on the finite cycle and $1-1/l$ on the circle by
\eqref{rep1}. For the left side, assign each coupled $(y,u)$ to the
representative of the same phase, or to the next grid point clockwise
on the circle. Each is assigned mass $1/l$. Integrate
$H_{z w_j}\le H_{zy}+H_{y w_j}$ for this assignment. By \eqref{rep2}
the resulting bound is $1+o(1)$ on the finite cycle and
$1+1/l+o(1)$ on the circle. Thus
\begin{equation}\label{quick}
 \sup_z\E_z\sigma\le e_l+o(1),\qquad
 e_l=0\ \text{on a finite cycle},\quad e_l=2/l\ \text{on the circle}.
\end{equation}
Restarting the cover at $\sigma$ bounds every $\gamma_z$ above by
$2+e_l+o(1)$. Send $l\to\infty$ in the circle case. This proves
the uniform mean claim.

For a start at $w_i$ the time to its predecessor $w_{i-1}$, indices
taken cyclically, converges by \eqref{mom} and
\eqref{rep1}--\eqref{rep2} to $W_q$ on the finite cycle and to the
constant $2-2/l$ on the circle. The remaining factors in \eqref{mom}
involve ordinary independent samples, so the same bounded product
argument applies. The mean gap from this time to the full cover is
$e_l+o(1)$. From any $z$ the full cover lies between the time from
$\sigma$ to the predecessor of the first representative hit and
$\sigma$ plus a fresh full cover from that representative. Indeed no
representative was visited before $\sigma$. The expected difference
between these bounds is at most $2e_l+o(1)$. This proves convergence
uniformly against bounded Lipschitz tests, letting $l$ increase at
the end on the circle. Uniform tails prove the moment assertions.

Finally in the natural coupling the Poissonized time is a sum of $C$
independent unit exponentials conditional on the discrete path. Thus
$\E_i(C^{\rm ct}-C)^2=\E_i C$, giving the discrete conclusion if
$K\to\infty$. Jensen's inequality transfers exponential moment bounds
to the step count in units of $K$.
\end{proof}
This proves Theorem~\ref{quant} except for the examples below.

\section{Rare states and uniform cycle geometry}\label{rare}
For a finite limiting cycle of at least three phases the stationary
approximation actually controls every pair of states. This relies
on the cover hypothesis as well as the geometry.

\begin{thm}[Uniform geometry for three or more phases]\label{strong}
Under \eqref{hyp}, if $d_q(H)\to0$ for fixed $3\le q<\infty$,
there are surjections $\varphi:V\to\Z/q\Z$ with
$\varphi_*\pi\to\nu_q$ and
\begin{equation}\label{sup}
           \max_{z,y}|H_{zy}-\HH_q(\varphi(z),\varphi(y))|\to0 .
\end{equation}
This fails in general when $q=2$.
\end{thm}

\begin{proof}
Use the finite representatives in \eqref{rep1}--\eqref{rep2}. It
suffices to prove $\max_z\min_i R_{z w_i}\to0$. Then assign each state
to a closest representative. The triangle inequality in each direction
gives \eqref{sup}, and \eqref{rep2} implies that a coupled sample is
assigned to its coupled phase with probability tending to one.

Suppose to the contrary that along a subsequence some $z=z_n$ stays
at positive commute distance from all representatives. Take limits
\[
 a_i=\lim H_{w_i z},\qquad b_i=\lim H_{z w_i},\qquad
 \eta_i=\lim\PP_z(X_\sigma=w_i)
\]
along a further subsequence. By \eqref{quick},
$b_i=\sum_j\eta_j\HH_q(j,i)$, so the $b_i$ average to one. If $a_i=0$
then $b_k\ge\HH_q(i,k)$ for every $k$ by the triangle inequality.
Averaging forces equality throughout, including $b_i=0$, a contradiction.
Hence all $a_i>0$.

Abbreviate $T_{w_i}$ to $T_i$ within this proof and use normalized
times. From $w_i$ the mean cover and the mean of $T_{i-1}$ both tend
to two. Consequently
\[
     \PP_{w_i}(T_{i-1}<T_z)\, H_{w_{i-1}z}
        =\E_{w_i}(T_z-T_{i-1})^+ \longrightarrow0.
\]
Thus $z$ is visited before the predecessor with probability tending to
one, for every representative start. Equation \eqref{race} also gives
\begin{equation}\label{insert}
                         a_i+b_{i-1}=2
\end{equation}
by applying it to the race of $z$ and the predecessor from $w_i$.
The representatives themselves are discovered in cyclic order with
probability tending to one from each $w_i$, by \eqref{rep1},
\eqref{race} and a finite union bound.

Take $j$ with $\eta_j>0$. From $w_{j+1}$, the probability of hitting
$z$ before $w_{j-1}$ tends to zero. Otherwise the next representative
after that hit could be $w_j$ with probability bounded away from zero,
contradicting the order $w_{j-1}$ before $w_j$ from $w_{j+1}$.
Here $q\ge3$ ensures distinct indices. Since $z$ precedes $w_j$ from
$w_{j+1}$ with high probability, the strong Markov property gives
$\PP_{w_{j-1}}(T_z<T_j)\to1$. From $w_{j-1}$ the next distinct
representative must be $w_j$ with high probability. Restarting at
$z$ therefore forces $\supp\eta\subseteq\{j-1,j\}$. This holds
for each $j$ in that support. For $q\ge3$ the support must be a
singleton $\{j\}$. But now $b_{j-1}=2$ and \eqref{insert} forces
$a_j=0$, the final contradiction.

For the exception take the path with endpoints $0,1$ and middle
point $z$. Each endpoint jumps to $z$ with probability $\alpha$
and otherwise holds, and $z$ chooses either endpoint equally.
The stationary masses are $1/(2+2\alpha)$ at each endpoint and
$\alpha/(1+\alpha)$ at $z$. The mean time from one endpoint to the
other is $2/\alpha+2$, and the times from an endpoint to $z$ and
from $z$ to that endpoint have means $1/\alpha$ and $1/\alpha+2$, respectively. Thus
$K=1/\alpha+1/(1+\alpha)$, $\Gamma\to2$ and $d_2(H)\to0$ as
$\alpha\downarrow0$, while the normalized commute from $z$ to
either endpoint tends to two. The two-phase commute takes only the
values zero and four.
\end{proof}

\begin{cor}[Bounded clocks]\label{bounded}
If $K$ stays bounded under \eqref{hyp}, then after further extraction
and relabeling, the state count is a fixed $q$ and
$P\to(1-p)I+pS_q$ for $0<p\le1$, where $S_q$ shifts forward by
one. The step cover converges from any start to the sum of $q-1$
independent geometric variables of parameter $p$ on $\{1,2,\ldots\}$.
\end{cor}
\begin{proof}
The trace of the inverse on mean-zero functions is $K$ before time
normalization, as also shown by the kernel formula below. Each
nontrivial eigenvalue $\lambda$ of $P$ has
$\Re(1/(1-\lambda))\ge1/2$, so $|V|\le2K+1$. Extract a fixed order
and convergent matrices. All unnormalized hitting means are bounded.
The limiting matrix is irreducible since each target is hit with
probability at least $1/2$ in a common finite time from every start.
The hitting means and stationary masses converge by the finite
linear systems. Distinct states have positive limiting distance and
all masses stay positive. Thus the limiting coupling of zero error
cannot have a circle coordinate (draw two phases at the same state),
and for a finite cycle it identifies states and phases bijectively.
The limiting hitting matrix is the directed cycle matrix times
$\lim K$. Its first-step equations determine $P$ uniquely, since the
centered inverse below determines the generator on mean-zero functions.
This gives $p=(q-1)/(2\lim K)$. The limiting cover in steps follows
by convergence of finite path probabilities and the uniform tails.
\end{proof}

\section{Dynamics and spectrum}\label{dynamics}
We prove Theorem~\ref{process} and the following path version. Write
$X(s)$ for the chain observed at Poissonized time $sK$.
\begin{thm}[Paths]\label{paths}
Under \eqref{hyp} on a subsequence with a fixed model, the phase maps
can be chosen with the following properties.
\begin{enumerate}
\item For $3\le q<\infty$ the phase paths converge in the Skorokhod
$J_1$ topology on any bounded time interval to the forward jump chain,
for any sequence of starts with convergent initial phases. Jointly
with the paths, $C^{\rm ct}/K$ converges to the time of its
$(q-1)$st jump.
\item On the circle, for every $T<\infty$ and $\epsilon>0$,
\[
 \sup_i\PP_i\left(\sup_{0\le s\le T}
  \operatorname{dist}_{\T}(\varphi(X(s)),\varphi(i)+s/2)>\epsilon
                                         \right)\to0 ,
\]
where $\operatorname{dist}_{\T}$ is shortest arc distance modulo one.
\end{enumerate}
\end{thm}

\subsection{The centered inverse}
Let $B_n$ be the inverse of $K(I-P)$ on $L^2_0(\pi)$ extended by zero
on constants. Its kernel relative to $\pi$ is
\begin{equation}\label{inverse}
                        B_n(i,j)=g_j-H_{ij}.
\end{equation}
Indeed both marginals of this kernel vanish. Applying $K(I-P)$ gives
the identity minus stationary averaging by the equation preceding
\eqref{mom}. The trace of $B_n$ is $\sum_i\pi_i g_i=1$.

Use the couplings in Theorem~\ref{geometry}. In $L^2(\rho_n)$ embed
the two spaces as functions of their respective coordinates and
extend both operators by zero on the corresponding orthogonal
complements. Denote by $B_q^\circ$ the model operator with kernel
$1-\HH_q$. By Jensen's inequality for the column means,
\[
   \|B_n-B_q^\circ\|_{\hs}
   \le 2\left(\E_{\rho_n\otimes\rho_n}
                   |H_{IJ}-\HH_q(x,y)|^2\right)^{1/2}\to0 .
\]
This is the asserted transport. The model operator is normal and
compact. The Fourier functions $e_j(x)=\exp(2\pi\ii jx/q)$ on
the finite cycle or $e_j(x)=\exp(2\pi\ii jx)$ on the circle diagonalize
it. Summing the geometric derivative or integrating by parts gives
exactly \eqref{spec}, denoted by $\beta_j$.

For completeness, away from the closed model spectrum including zero,
the model resolvent has norm at most the reciprocal of the distance
to this set. Norm convergence and the Neumann series exclude any
other nonzero limit point. Around each isolated nonzero eigenvalue
choose a small circle separating it from all others and from zero.
Integration of the resolvents on this contour gives spectral projections
whose norm difference tends to zero. Projections within distance less
than one have equal ranks, by injectivity of each on the other's range.
This proves the assertion with multiplicities even though the
approximating matrices need not be normal.

\subsection{Measurable phases and stationary dynamics}
In the coupled space $B_n e_1$ is state-measurable and converges
in $L^2$ to $\beta_1 e_1$. Choose a phase $\varphi(i)$ whose first
character is nearest to $(B_n e_1)(i)/\beta_1$. Its distance to
$e_1(x)$ is bounded by twice the approximation error for the paired
$(i,x)$. Thus $\varphi_*\pi\Rightarrow\nu_q$ and, for each fixed
Fourier mode, $f_j=e_j\circ\varphi$ differs from $e_j(x)$ by
$o(1)$ in $L^2(\rho_n)$. For $3\le q<\infty$ the maps of
Theorem~\ref{strong} have the same property and may be used directly.

For each nonconstant mode put $u_j=B_n f_j/\beta_j$, and
$\mathcal L_n=K(P-I)$. Then
\begin{equation}\label{gen}
 \|u_j-f_j\|_2\to0,\qquad
  \mathcal L_n u_j=-(f_j-\pi f_j)/\beta_j,\qquad \pi f_j\to0.
\end{equation}
The stationary semigroup is an $L^2$ contraction by Jensen's
inequality. Integrating the derivative of
$e^{(s-a)\mathcal L_n}e^{-a/\beta_j}u_j$ from $a=0$ to $s$ gives,
uniformly on bounded intervals,
\[
        \|e^{s\mathcal L_n} f_j-e^{-s/\beta_j} f_j\|_2=o(1).
\]
Successive conditioning gives convergence of products of characters
at finitely many times, since multiplication by characters preserves
norm and adds indices. Fourier approximation then proves the stated
stationary finite-dimensional convergence, including the case $q=2$.

\subsection{Path convergence on a finite cycle}
When $3\le q<\infty$, \eqref{sup} and convergence of the phase masses
give \eqref{gen} and the semigroup approximation in the supremum norm.
This proves convergence of finite-dimensional distributions from
arbitrary converging phases. To check tightness, take the first mode.
For all starts $i$, uniformly in $0\le s\le h$,
\[
 \E_i|f_1(X(s))-f_1(i)|^2
   =2-2\Re\big(\overline{f_1(i)}(e^{s\mathcal L_n}f_1)(i)\big)
   \le O(h)+o(1).
\]
The bound holds after any bounded stopping time by the strong Markov
property. As different phase values have a fixed positive separation,
Aldous's tightness criterion \cite{Aldous} applies. Together with the
finite-dimensional convergence to the stochastically continuous jump
chain this proves the $J_1$ assertion.

The first time all phases have been seen is bounded above by the
full cover. It converges jointly with the path to the time of the
$(q-1)$st jump. Indeed on a finite alphabet $J_1$ convergence aligns
the visited phases exactly under time changes tending uniformly to
the identity on compact intervals with continuity endpoints. The
limiting visit time is finite almost surely, so one may first work
on a long compact interval and then let it grow. The phase cover has
uniformly integrable tails by Section~\ref{tails}. Its mean tends
to two, as does the full mean from every start by
Theorem~\ref{uniform}. Their nonnegative difference thus tends to
zero in $L^1$, proving the joint statement.

\subsection{The circle and all starting states}
In this case $\beta_1=\ii/\pi$. Set $u=u_1$, $f=f_1$.
Then $\|\mathcal L_n u-\ii\pi u\|_2\to0$ and $u$ is uniformly
bounded by \eqref{inverse}. At stationarity the martingale
\[
  M_s=u(X(s))-u(X(0))-\int_0^s\mathcal L_n u(X(a))\,da
\]
satisfies
\[
 \E_\pi|M_T|^2
   = T\sum_{x,y}\pi_x K P_{xy}|u(y)-u(x)|^2
   =-2T\Re\ip{u}{\mathcal L_n u}_{\pi}\longrightarrow0 .
\]
The equality follows from the jump quadratic variation and
stationarity, and the limit uses the purely imaginary drift.
Doob's inequality and integration of the drift error (or Gronwall's
inequality) give
\begin{equation}\label{rot}
   \E_\pi\sup_{s\le T}
      |u(X(s))-e^{\ii\pi s}u(X(0))|^2\longrightarrow0 .
\end{equation}
Moreover $\big||u(X(0))|-1\big|\to0$ in probability. Equation \eqref{rot}
therefore holds as a uniform approximation to unit modulus along
the whole stationary path on a fixed interval. With probability at
least $1-\Gamma/6$ such a path visits every state by time six.
Intersecting these events shows $\max_i \big||u(i)|-1\big|\to0$.

Replace the phase map by the argument of $u$ divided by $2\pi$ modulo
one, which changes its stationary character by $o(1)$ in $L^2$.
To make \eqref{rot} uniform in the start, stop a stationary path upon
first hitting $i$. It does so by time six with probability uniformly
bounded below. A deviation greater than $\epsilon$ from rotation in
the following $T$ units forces a deviation greater than $\epsilon/2$
for the original path on $[0,6+T]$, by the triangle inequality and
unit modulus of the rotation factor. Apply the strong Markov property
and \eqref{rot}. This proves Theorem~\ref{paths} on the circle.

\section{Discovery of stationary mass and the cost of direction}\label{mass}
The last visit time is only one statistic of a tour. There is also
a limit law for the full mass discovered during the tour. In this
section write $\tau_y=T_y^{\rm ct}/K$ and $D=C^{\rm ct}/K$.

\begin{thm}[Discovery measure]\label{discover}
Under \eqref{hyp} on a subsequence with a fixed model, form the random
probability measure
\[
                        M_n=\sum_{y\in V}\pi_y\delta_{\tau_y}.
\]
For arbitrary initial laws, the joint limit of $(M_n,D)$ is
\begin{equation}\label{masslaw}
 \begin{cases}
  \displaystyle\left(\frac1q\sum_{j=0}^{q-1}\delta_{S_j},S_{q-1}\right),
   & 2\le q<\infty,\\[6pt]
  (\mathrm{Unif}[0,2],2), & q=\infty,
 \end{cases}
\end{equation}
where $S_0=0$ and the successive gaps are independent exponentials
of rate $(q-1)/2$. The measure coordinate has the $1$-Wasserstein
topology. On the circle the mass discovered by time $sK$ converges
in probability, uniformly over $s\ge0$, to $\min(s/2,1)$.
\end{thm}

\begin{proof}
First suppose $q$ is finite and start at a representative $w_i$ of
Section~\ref{allstarts}. From any start the expected absolute difference
between $\tau_y$ and $\tau_z$ is at most $R_{yz}$ by the strong Markov
property at the earlier hit. Couple every $y$ with its phase $j$ and
use \eqref{rep2}. It follows that
\[
   \E W_1\left(M_n,\frac1q\sum_{j=0}^{q-1}\delta_{\tau_{w_j}}\right)
     \le\int R_{y w_j}\,d\rho(y,j)\longrightarrow0 .
\]
By \eqref{race} the representatives are discovered in cyclic order
with probability tending to one. The successive passage times obtained
by waiting for each next representative in cyclic order are independent
by the strong Markov property. Each converges to the exponential law
specified above by \eqref{mom} and \eqref{rep1}--\eqref{rep2}. Their
sum agrees with the time of the predecessor on the order event, and
$D-\tau_{w_{i-1}}$ tends to zero in mean by Theorem~\ref{uniform}.
This gives the joint convergence from any representative.

For an arbitrary start let $\sigma$ be as in \eqref{quick}. Replace
all first visits by the first visits at or after $\sigma$, still
timed from zero. These new times dominate the old ones. The expected
$\pi$-weighted sum of the differences is \emph{exactly} $\E\sigma$,
because the mean time to a stationary target equals one from every
state both before and after the restart. This controls the Wasserstein
error under the coupling by equal state labels. The new cover also
dominates the old one and the difference has expectation $o(1)$ by
\eqref{quick} and Theorem~\ref{uniform}. Removing the time shift now
costs $o(1)$ in mean. This proves \eqref{masslaw} for finite $q$,
including two phases.

On the circle the phase distribution of $\pi$ converges to uniform,
hence its discrepancy on all arcs tends to zero by partitioning into
a fixed fine grid and then refining. By Theorems~\ref{uniform}
and \ref{paths}, with probability tending to one the cover time is
within $\eta$ of two and every visit up to that time has phase
within $\eta$ of deterministic rotation. Outside the arc of radius
$2\eta$ around the initial phase this pins down each $\tau_y$ to
within $2\eta$ of twice its forward phase distance from the initial
phase. The exceptional arc has mass at most $4\eta+o(1)$ uniformly.
The times are bounded by $2+\eta$ on this event. Sending $\eta$ to
zero gives the Wasserstein limit and the asserted uniform convergence
of distribution functions, by continuity of the limiting distribution.
\end{proof}

\subsection{An entropy obstruction to more than two phases}
For a stationary transition write
\[
 \mathfrak e(P)=\sum_{x,y}\pi_x P_{xy}
              \log\frac{\pi_xP_{xy}}{\pi_yP_{yx}},
\]
with zero terms omitted and a positive numerator over zero giving
infinite entropy production. This measures the relative entropy of one
stationary step against its reversal.
\begin{cor}\label{entropy}
Under \eqref{hyp}, if $\limsup K\mathfrak e(P)<\infty$, the normalized
Poissonized cover converges from every start to a mean-one exponential.
Along every limiting model with three or more phases, including the
circle, $K\mathfrak e(P)\to\infty$.
\end{cor}
\begin{proof}
Compare a stationary Poissonized trajectory of length $sK$ to its
reversal, retaining the clock events. Conditional on the number of
steps the log likelihood ratio is a sum of the one-step log ratios,
so the relative entropy is $sK\mathfrak e(P)$. By the log-sum
inequality it dominates the relative entropy of any finite statistic
of the ordered endpoint phases against its reversed version.

For finite $q\ge3$, take the indicator of a forward displacement
of one phase. By Theorem~\ref{process} its limiting success probabilities
in the two directions are
\[
 a_s=\PP(\poi(\lambda s)\equiv1\bmod q),\qquad
 b_s=\PP(\poi(\lambda s)\equiv q-1\bmod q),\qquad \lambda=(q-1)/2 .
\]
As $s\downarrow0$, $a_s\sim\lambda s$ and
$b_s\sim(\lambda s)^{q-1}/(q-1)!$. The binary relative entropy
divided by $s$ grows as $\lambda(q-2)\log(1/s)$. Taking the chain
limit first and then $s\downarrow0$ proves divergence. On the circle
take $s=1/2$ and a small arc around displacement $1/4$. The forward
probability tends to one and the reversed probability to zero, which
suffices. Theorem~\ref{geometry} now leaves only $q=2$ under bounded
entropy production in units of $K$.
\end{proof}

\section{An additive lower bound for all reversible chains}\label{additive}
This section is independent of the limit classification. It uses
the finite comparison in Section~\ref{finite}. Here $n=|V|\to\infty$,
$L=\log n$, and all times are in \emph{steps}. Write
$F_0=\E_\pi C$, $h_{ij}=\E_i T_j$, $r_{ij}=h_{ij}+h_{ji}$,
$b_j=\E_\pi T_j$. For an integer $m\ge1$ put
$Q_m=\sum_{t=0}^{m-1}P^t$ and $a_i(m)=Q_m(i,i)$.
The notation $[u]_+$ means $\max(u,0)$.

\begin{thm}[Additive return bounds]\label{ret}
For all irreducible reversible chains, uniformly in the stationary law,
holding probabilities and graph, one has
\begin{equation}\label{plainadd}
 \boxed{\quad \E_\pi C\ \ge\ K+n\log n-O(n\log\log n).\quad}
\end{equation}
More generally, for absolute constants $c_1,c_2$ and all sufficiently
large $n$, simultaneously for every even $2\le m\le 2n$,
\begin{equation}\label{onescale}
 F_0\ge K+(1-c_1/L)\,[\log(n/m)-c_2\log L]_+\,\tr Q_m .
\end{equation}
One can also sum returns at different scales in a single inequality,
\begin{equation}\label{multiscale}
 F_0\ge K+(1-c_1/L)
 \sum_{t=0}^{n-1}\tr(P^t)
     \left[\log\frac{n}{t+1}-c_2\sqrt{L\log L}\right]_+ .
\end{equation}
\end{thm}

For example, for fixed $0<\alpha<1$, the coefficient retained for
returns at times of order $n^\alpha$ in \eqref{multiscale} is
$(1-\alpha-o(1))\log n$. The single-scale bound at $m=2$ gives
\eqref{plainadd}. More generally it retains the entire initial segment
of the return trace with an error of order $\log\log n$ in the
coefficient for any fixed power of $\log n$. Compare Goel's
leading-order bound and criteria for large $K$ or a large individual
return trace \cite[Theorems 1.1--1.2]{Goel}. The argument below
keeps the initial random-target cost and uses the same permutation
for contributions at different scales.

\subsection{Resistance and a permutation of targets}
Since $P$ is self-adjoint on $L^2(\pi)$, for even $m$ and
$f=\1_{\{i\}}/\pi_i-\1_{\{j\}}/\pi_j$,
\[
 r_{ij}=\ip{f}{(I-P)^{-1}f}_\pi
        \ge\ip{f}{Q_m f}_\pi
   =\frac{a_i(m)}{\pi_i}+\frac{a_j(m)}{\pi_j}
                       -2\frac{Q_m(i,j)}{\pi_j}.
\]
The inverse is on mean-zero vectors. The first equality is
\eqref{inverse} in steps. The inequality follows from
$\lambda^m/(1-\lambda)\ge0$ for every nonconstant eigenvalue.
Also $2h_{ij}=r_{ij}+b_j-b_i$ by \eqref{reverse}.

Fix a class $S$ of size $s\ge1$. Suppose the largest to smallest
ratio within $S$ is at most $1+\eta$ for $\pi_i$ and for each
$a_i(m)$ on a given list of $J$ increasing even scales $\mathcal M$.
Suppose also that the oscillation of $b_i$ on $S$ is at most $w$.
Use superscripts $+,-$ for class maxima and minima. In the rest
of the proof $\eta=1/L$, $w=F_0/L^3$, and $L$ is sufficiently large.

Expose an independent uniform permutation of $S$ in the order
$Y_1,\ldots,Y_s$. Let $B_j$ be the time to cover the first $j$ targets.
Following the permutation argument of Matthews \cite{Matthews},
the event that $Y_j$ is unvisited at $B_{j-1}$ has probability $1/j$.
Indeed conditional on the unordered first $j$ targets and the whole
walk, the last discovered one has probability $1/j$ to be $Y_j$.
For the increment itself, use the strong Markov property at
$B_{j-1}$ with the list known. If $x=X_{B_{j-1}}$, the conditional
mean increment is the event indicator times $h_{xY_j}$. For
$2\le j\le s/2$ and any $m\in\mathcal M$ the preceding resistance
bound gives
\begin{equation}\label{incr}
 \E(B_j-B_{j-1})
 \ge \frac1j\left(\frac{a^-(m)}{\pi^+}-\frac w2\right)
                   -\frac{m}{(s-j+1)\pi^-}.
\end{equation}
For the last term we drop the event indicator and condition only on
the previous targets and the walk up to $B_{j-1}$. Then $Y_j$ is
uniform over the remaining $s-j+1$ labels, and the relevant row of
$Q_m$ is nonnegative with sum $m$. This conditioning order is
important.

\subsection{Keeping the first hit and summing the scales}
At index $j\ge2$ choose the largest listed $m$ satisfying
\[
           j\le u_m:=\frac{s\,a^-(m)}{mL^2},
\]
or ignore the increment if there is none. Since $a^-(m)\le m$,
any such $j$ is at most $s/2$. The last term of \eqref{incr} is at
most $2(1+\eta)/L^2$ times $a^-(m)/(j\pi^+)$. Multiply by
$\pi(S)$ and use $\pi(S)\ge s\pi^+/(1+\eta)$ and
$\sum_{i\in S}a_i(m)\le s(1+\eta)a^-(m)$. For the chosen scale
$m_j$ this gives
\begin{equation}\label{pay}
 \pi(S)\E(B_j-B_{j-1})\ge
    \frac{1-O(1/L)}{j}\sum_{i\in S}a_i(m_j)-\frac{\pi(S)w}{2j}.
\end{equation}

Write $M=\max\mathcal M$ and let $m(t)$ be the first listed scale
exceeding $t$, for $0\le t<M$. For every $2\le j\le u_{m(t)}$
the chosen scale is at least $m(t)$, hence $(P^t)_{ii}$ contributes
to $a_i(m_j)$. Nonnegativity allows us to count each time $t$ in
this way, since the partial sum contains all such terms together.
The sum of $1/j$ for these $j$ is at least
$[\log u_{m(t)}-1]_+$. The first target has expected hitting time
$s^{-1}\sum_{i\in S}b_i$ from stationarity. Its contribution after
multiplication by $\pi(S)$ is at least
$(1+\eta)^{-1}\sum_{i\in S}\pi_i b_i$.

Partition the full state space into $N$ such classes. The weighted
sum of their expected cover times is at most $F_0$ since
$\sum_S\pi(S)=1$. Summing the first hits pays at least $K/(1+\eta)$.
The total error from $w$ in \eqref{pay} is $O(F_0/L^2)$.
For a class and a scale with $s\,a^-(m)\ge n e^{-d}$ we can use
\[
          [\log u_m-1]_+\ge
           [\log(n/m)-d-2\log L-1]_+ .
\]
For a class and scale failing this condition, the loss from inserting
the right side for all times assigned to this scale is at most
$L\sum_{i\in S}a_i(m)\le L(1+\eta)n e^{-d}$.
Take $d=\log(NJ)+5\log L$ to bound the combined loss by
$O(n/L^4)$. As $F_0\ge n-1$, we obtain
\begin{align}
 (1+O(1/L))F_0
 &\ge K+(1-O(1/L))\,A,\label{addwork}\\
 A&=\sum_{t=0}^{M-1}\tr(P^t)
       [\log(n/m(t))-\log(NJ)-7\log L-1]_+ .\notag
\end{align}
Here the $O(1/L)$ on the left also absorbs the loss in $K$, since
$K\le F_0/2$. In fact $F_0\ge K+(1-O(1/L))A$. If $F_0\ge K+A$
there is nothing to show. Otherwise $F_0<2A$ by $K\le F_0/2$,
and the error on the left of \eqref{addwork} can be absorbed in $A$.

\subsection{Counting the classes}
It suffices to treat $F_0\le n^3$. Otherwise $F_0-K\ge F_0/2$
dominates either return sum, each bounded by $2n^2 L$. In the
remaining case $1/\pi_i\le1+\max_j h_{ji}\le1+K+F_0$ by the
return-time formula. Geometric bins of ratio $1+1/L$ for $\pi_i$
and for $1\le a_i(m)\le 2n$ use $O(L^2)$ bins per coordinate.
Equal intervals of width $w$ for $0\le b_i\le F_0$ use at most
$1+L^3$ bins. The joint partition has
$\log(NJ)=O((J+1)\log L)$. A single scale proves \eqref{onescale}.

For \eqref{multiscale} put $D_0=\sqrt{L\log L}$. Take the numbers
$\exp(k D_0)$ for integers $k\ge0$ below the cutoff $n$, rounding
each up to the next even integer, and include $n$ rounded up to
an even integer. Remove duplicates. Then $J=O(1+L/D_0)$ and
$m(t)\le 3e^{D_0}(t+1)$ for $t<n$. It follows that
$\log(NJ)=O(D_0)$ and \eqref{addwork} gives \eqref{multiscale}.
This completes the proof of Theorem~\ref{ret}.

\subsection{Consequences at the two different minima}
\begin{cor}\label{sizes}
For reversible chains the following conclusions hold.
\begin{enumerate}
\item If $F_0\sim n\log n$, then $K=o(n\log n)$ and for every
fixed $0<\alpha<1$,
\[
        \sum_{t=1}^{\lfloor n^\alpha\rfloor}\tr(P^t)=o(n).
\]
In fact $F_0\le n\log n+O(n)$ forces
\[
  K+(\log n)\sum_{t=1}^{\lfloor n^\alpha\rfloor}\tr(P^t)
                        = O_\alpha(n\log\log n).
\]
\item If $F_0/(2K)\to1$, then $K/(n\log n)\to\infty$.
\end{enumerate}
\end{cor}
\begin{proof}
For the first part, isolate $t=0$ in \eqref{multiscale}. For
$1\le t\le n^\alpha$ all remaining coefficients are at least
$(1-\alpha-o(1))\log n$. For the sharper statement use \eqref{addwork}
with just two scales, $2$ and the least even integer strictly above
$n^\alpha$. Then $\log(NJ)=O(\log L)$, the coefficient at zero
is $L-O(\log L)$ and those at $1\le t\le n^\alpha$ are at least
$(1-\alpha)L-O(\log L)$. The multiplicative loss $O(1/L)$ costs
only $O(n)$ under the stated upper bound on $F_0$.

For the second part we give the extra argument, since the additive
bound alone gives only a constant lower bound on $K/(n\log n)$.
Suppose on a subsequence $K=O(n\log n)$. The limiting model is
$q=2$ by reversibility. Use the two representatives of
Section~\ref{allstarts}. By \eqref{rep2} there are two disjoint
sets $A_i$ consisting of states within normalized commute distance
$o(1)$ of $w_i$, with union of stationary mass $1-o(1)$.
Take the threshold to zero sufficiently slowly.

Here is a useful elementary estimate. Every set $S$ of size
$s\ge c n$ for fixed $c>0$ needs expected time at least
$c' s\log n/\pi(S)$ to cover from any start for all large $n$,
where $c'>0$ is an absolute constant. Indeed at least half the states
in $S$ have mass at most $2\pi(S)/s$. For each such state $x$ and
any other state $y$,
$r_{xy}\ge1/\pi_x$ by the positive return time to $x$ on a trip
from $x$ through $y$ and back. Bin $b_x$ into intervals of width
$s/(4\pi(S))$. There are $O(\log n)$ bins since $F_0=O(n\log n)$.
The largest bin has order at least a constant times $n/\log n$ and
all directed mean hitting times between distinct points in it are
at least $s/(8\pi(S))$. The permutation argument above, retaining
increments from $j=2$ through the entire bin, proves the estimate.

The complement of $A_0\cup A_1$ must therefore have size $o(n)$,
since its mass vanishes and $F_0=O(n\log n)$. Some $A_i$ has size
at least $n/3$ along a further subsequence. Start at the other
representative. The mean time to enter $A_i$ is at least
$(2-o(1))K$, because the remaining mean time to $w_i$ after entry
is $o(K)$. But from the first point of entry, covering $A_i$ still
requires expected time at least a constant times $n\log n$.
This contradicts Theorem~\ref{uniform}.
\end{proof}

There is also a size restriction in the directed case. At a fixed
finite limiting $q$ and $n\to\infty$, one necessarily has $K/n\to
\infty$. The $q-1$ nonzero limiting eigenvalues in \eqref{spec}
sum to one, already the entire trace of \eqref{inverse}. The
remaining $n-q$ nonconstant eigenvalues each have real part at
least $1/(2K)$, which proves the assertion. The next section gives
examples showing that the different growth requirements in the
directed and reversible cases are sharp.

\section{Realizations and a necessary qualification}\label{examples}
A uniform directed cycle with no holding and $n\to\infty$ has
$K=(n-1)/2$ and $C=n-1$ in steps. Its limiting law is the constant
in \eqref{erl}. For fixed $q$ the directed $q$-cycle realizes the
corresponding Erlang law exactly under Poissonization.

For examples of growing order with a fixed number $q$ of phases,
replace each phase by $m$ states. At each step advance one phase with
probability $p$ and stay in the current phase otherwise. Choose a uniform
state in the resulting phase independently. Stationarity is uniform.
From a state in a different phase, at forward distance $d$, the mean
time to a specified target is
\[
                    d/p+q(m-1).
\]
Indeed from a different state in the target phase the mean is $qm$,
since the one-step transition law is identical to that from the
target, whose mean positive return time is $qm$. Averaging over the
first uniform state in the target phase proves the formula. Thus
\begin{equation}\label{exampleK}
                K=q(m-1)+(q-1)/(2p).
\end{equation}

Write $\mathcal H_m=\sum_{i=1}^m1/i$. For $p=m^{-2}$ a given phase
visit ends before all its states have been seen with probability at
most $p m\mathcal H_m$. To see this, expose an infinite sequence
of within-phase draws independently of the exit coins. A union bound
up to the coupon collection time gives the claim, even discarding
the arrival draw. In one round of $q$ phases, the expected time to
enter the last phase is $(q-1)/p$. The extra time spent there until
coverage of that phase or exit has expectation at most $m\mathcal H_m$.
If any phase visit failed, allow a completely new round from the next
phase, finishing the current round first. For precision, if one of
the first $q-1$ visits failed, we may spend the entire last holding
time, of mean $1/p$, at extra expected cost at most
$(q-1)m\mathcal H_m$ by independence. Therefore, for the worst mean
cover $M$,
\[
 M\le (q-1)/p+q m\mathcal H_m+qpm\mathcal H_m M .
\]
This proves $\Gamma\to2$ by \eqref{exampleK}. The phase map gives
$d_q(H)\to0$ and all the laws of Theorem~\ref{quant} are realized.

In fact the proof requires only $p m\log m\to0$. For $q=2$ this
construction is reversible. Taking $p=1/(m\log m\,f(m))$ with
$f(m)\to\infty$ arbitrarily slowly realizes the reversible threshold
of Corollary~\ref{sizes} up to an arbitrarily slowly diverging factor.

Now take $p=1/(m\sqrt{\log m})$ for large $m$. The same formulas
still give uniform convergence \eqref{sup} of the hitting matrix.
However even one phase requires at least $m\mathcal H_{m-1}$ further
within-phase draws on average after its first state is known.
Consequently $\Gamma\to\infty$. This explains the sampled-cover
condition in Theorem~\ref{converse}. The mean hitting geometry alone
can miss a large coupon collection cost.

For a directed realization closer to the linear scale, use $q$
phases with $m$ positions each. Advance deterministically through
positions $0,\ldots,m-1$. At the end return to position zero of
the same phase with probability $1-p$, or to position zero of the
next phase with probability $p$. Stationarity is uniform. From
position zero, reaching position $j$ at forward phase distance $d$
has mean $dm/p+j$, so
\[
           K=(m-1)/2+(q-1)m/(2p).
\]
The mean cover from position zero is exactly $2K$, by waiting until
the end of the last new phase. From any position the mean is at
most $m+2K$, by restarting at the first reset. For $p\to0$ we have
$\Gamma\to2$ and $d_q(H)\to0$. Indeed within a phase a target behind
the starting position may be missed at the reset, with probability
$p$ and conditional extra mean at most $(q-1)m/p+m$. Thus all
within-phase means are $O_q(m)$, and triangle inequalities compare
all interphase means with those from position zero up to $O_q(m)$.
Taking $1/p$ arbitrarily slowly divergent attains the directed
threshold up to the same qualification.

\begingroup\setlength{\parskip}{1.2pt}\small
\section{Checks and scope of verification}
The accompanying program uses rational arithmetic. It solves the first
two Poissonized cover moments both by killed matrices with
inclusion-exclusion and by a recursion on visited sets. It compares
the results for every starting state and checks the hitting, reversal,
residual and race identities. The $1{,}782$ cases include all $1{,}625$
strongly connected loopless simple directed graphs on two through four
labeled vertices with equal outgoing probabilities. The program also
checks $2{,}880$ individual hitting moments through order six on
directed cycles.

A second program checks \eqref{incr} and the truncated resistance
bound on $821$ reversible examples. It uses exact inclusion-exclusion
averaged over subsets to compute the permutation increments. There
are $24{,}213$ resistance and $9{,}705$ increment inequalities.
An additional $1{,}344$ evaluations use the formulas for a uniform
refresh chain, with $851$ strictly positive lower bounds. The program
also checks the directed scan formula on twelve examples.

A separate finite test works on putative atomic limits after merging
zero distances. It uses integer distances from one to the grid maximum
and positive integer weights up to four, each vector reduced to
greatest common divisor one. It fixes a saturated order, enforces
\eqref{mono}, and checks the minimum-row requirements at the two
ends. For every label minimizing the weighted row sum of $R$, a
saturated tour starting there must end at a minimizer. Every pair
ordering of positive race probability must occur in such a tour.
Triangle slacks and race numerators are unchanged on adding a potential
difference to $H$. Thus for this test one may set forward entries
to zero and backward entries to the corresponding commute distances.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
 \toprule
 Classes & Grid maximum & Metric and weight pairs & End minima & Survivors\\
 \midrule
 2 & 5 & 11 & 1 & 1\\
 3 & 5 & 2,090 & 26 & 1\\
 4 & 5 & 140,771 & 691 & 1\\
 5 & 3 & 432,076 & 1,853 & 1\\
 \bottomrule
\end{tabular}
\end{center}
Only equal weights with constant off-diagonal distance survive each
grid. These finite checks test identities and necessary restrictions.
The limit classification, the treatment of diffuse mass and uniformity
over starting states rely on the proofs above. 
\subsection*{AI-Assistance Disclosure}
Proof exploration, manuscript drafting, multi-role internal mathematical auditing, verification scripting, and \LaTeX{} typesetting were conducted with AI assistance (OpenAI Astra 6.3). All theorems and proofs in this paper are unconditional and do not rely on numerical or symbolic computation; the accompanying verification archive is provided solely as an independent sanity check on finite identities and instances. Independent human peer review and formal historical priority remain unestablished.

\endgroup

\end{document}